\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage{tikz}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{link}{HTML}{155673}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfauthor={Ben Lund},pdftitle={Point degrees and the Strong Dirac conjecture}}
\newcommand{\paperkeywords}{Strong Dirac conjecture, incidence geometry, point degrees, line arrangements, real projective geometry, stability, frame energy}
\hypersetup{pdfkeywords={\paperkeywords}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\DeclareMathOperator{\tr}{tr}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}}
\title{\vspace{-2ex}\bfseries Point degrees and the Strong Dirac conjecture}
\author{Ben Lund\thanks{Institute of Mathematics and Interdisciplinary Sciences, Xidian University, Xi'an China. 
\url{lund.ben@gmail.com}}}
\date{\today}
\begin{document}
\maketitle

\begin{abstract}
Let $D$ be the maximum number of distinct lines spanned through any point of a noncollinear set of $n$ points in the real plane.
We prove that
$D\ge(1/3+\delta)n$ for some absolute $\delta>0$. Over the complex numbers the bound $n/3+1$ is sharp.

More generally, put $c_d=1-2/(d+1)$.
For each $d\ge2$ there is a $\delta_d>0$ such that if a set of $n$ points spanning real projective $d$-space satisfies $D\le(c_d+\delta_d)n$, then $d$ is odd and the points lie on $(d+1)/2$ pairwise skew lines.
This gives a gap between the real and complex bounds in every even dimension and a stability theorem in every odd dimension.

\end{abstract}

\section{Introduction}\label{sec:intro}

Let $P$ be a noncollinear set of $n$ points in the real projective plane.
For distinct points $x,y$, let $\ell(x,y)$ denote their \emph{join}, the line through them.
The \emph{degree} of $x\in P$ is the number of distinct lines joining $x$ to the other points of $P$.
Write
\[
 \deg_P(x)=\big|\{\ell(x,y):y\in P\setminus\{x\}\}\big|,\qquad
 D=D(P)=\max_{x\in P}\deg_P(x).
\]
Dually, in a nonconcurrent arrangement of $n$ projective lines, $D$ is the largest number of vertices on a line.

In 1951, Dirac~\cite{Dirac} conjectured that $D\ge\lceil n/2\rceil$.
Independently, Motzkin~\cite[p.~452]{Motzkin} raised the same question, observing that an affirmative answer would imply the Sylvester--Gallai theorem.
Although counterexamples to Dirac's original conjecture are known, the following weaker formulation, appearing in Brass, Moser and Pach~\cite[Conjecture~4, p.~313]{BMP}, remains open.
See Gr\"unbaum~\cite{Grunbaum} for a discussion of the history of the conjecture.

\begin{conjecture}[Strong Dirac]\label{conj:dirac}
There is an absolute constant $C$ such that $D(P)\ge n/2-C$.
\end{conjecture}

Even $D\ge n/2-o(n)$ would be a substantial step.
The coefficient cannot exceed $1/2$.
For instance, the vertices of a regular $N$-gon together with its $N$ chord directions at infinity give $D=N$ for large $N$.
The additive question is delicate.
See Akiyama, Ito, Kobayashi and Nakamura~\cite{AIKN} and Hughes~\cite{Hreal} for examples with $D\le\lfloor n/2\rfloor$, and \cite{lattice} for a set of $2329$ points with $D=1156$.

Beck~\cite{Beck} and Szemer\'edi and Trotter~\cite{ST} independently proved that $D=\Omega(n)$. Following several improvements to the constant, Han~\cite{Han} observed that work of Langer~\cite{Langer} implies $D\ge n/3+1$ (see also de Zeeuw~\cite{dZ}). This bound holds even over $\C$, where it is sharp.
Our first result separates the real and complex problems.

\begin{theorem}\label{th:gap}
There is an absolute constant $\delta>0$ such that every noncollinear set of $n$ real planar points satisfies
\[
                         D\ge(1/3+\delta)n .
\]
\end{theorem}

The proof gives an effectively computable but extremely small value of $\delta$. It would be interesting to obtain a substantially larger improvement, or a simpler proof.

The case of exact equality in the real bound $D\ge n/3+1$ was already understood. Indeed, if $D=n/3+1$, then no line contains more than $D\le 2n/3$ points, as one sees by looking from a point off the line. Langer's inequality gives average degree at least $n/3+1$, so every point has this degree. The dual arrangement therefore has the \emph{Hirzebruch property}. Panov~\cite[Theorem~1.1]{Panov} classified the real arrangements with this property up to projective equivalence. There are just four, with $3,6,9$ and $15$ lines (see also de Borbon~\cite{dB}). For $n>15$ this excludes equality, whereas Theorem~\ref{th:gap} gives a gap linear in $n$ for large $n$.

Much stronger bounds are known under restrictions on the maximum number of collinear points. For fixed $K$, a recent preprint of Thrubwell~\cite[Corollary~A.3]{Thrubwell} gives a bound on the number of collinear triples which implies $D\ge\lfloor n/2\rfloor+1$ for sufficiently large $n$ if at most $K$ points are collinear. In another recent preprint, Hughes~\cite{Hsurplus} obtains $D>(1/3+10^{-5})n$ for sufficiently large $n$ if at most $n/200$ points are collinear, in the more general setting of pseudolines.

\subsection{Real and complex point sets in higher dimensions}\label{sec:spaceintro}

The argument for Theorem~\ref{th:gap} extends to point sets spanning higher-dimensional projective spaces and explains why the real and complex problems have different answers in even dimensions and the same leading coefficient in odd dimensions.

In higher dimensions let $D$ again denote the maximum number of distinct spanned lines through one of the points.
For projective dimension $d$ put
\[
                          c_d=1-\frac{2}{d+1}.
\]
Kroeker and Lund~\cite{KL} proved that every spanning set of $n$ points in $\PP^d(\C)$, $d\ge2$, satisfies $D\ge c_dn+1$.
To see sharpness, take the points
\[
 [e_i-\zeta e_j],\qquad 1\le i<j\le d+1,\qquad \zeta^m=1,\quad m\ge2 .
\]
Here $e_1,\ldots,e_{d+1}$ are the standard basis vectors, and $[v]$ denotes the projective point represented by $v$.
At a point with indices $i,j$ there is one line to the other points with those indices.
For each third index $k$, the points with indices $i,k$ and $j,k$ pair off on $m$ lines through the given point, by multiplication of roots of unity.
Every point on a disjoint index pair gives a separate line, as one sees by inspecting the four coordinates.
Hence
\[
        D=1+m(d-1)+m\binom{d-1}{2}=1+c_dn .
\]
In the plane this is the point set dual to the Fermat arrangement.

In odd dimensions the same lower bound is sharp over $\R$.
Take $m\ge2$ points on each of $(d+1)/2$ pairwise skew lines spanning $\PP^d(\R)$.
Through each point there is one line to the other points on its own line and a separate line to every point on the other lines. Thus
\[
                     D=1+\frac{d-1}{2}m=c_dn+1 .
\]

For comparison, de Borbon and Panov~\cite[Theorem~1.2]{dBP} classify the irreducible configurations of $n>d+1$ points spanning $\PP^d(\C)$ for which $D=c_dn+1$. Here irreducibility means that the points cannot be partitioned into two nonempty sets whose vector spans form a direct sum. They show that every point has degree $c_dn+1$ and that the dual arrangement is projectively equivalent to the mirrors of a finite unitary reflection group.

Over $\R$ we show that the construction on skew lines accounts for all spanning sets sufficiently close to the bound, allowing the numbers of points on the lines to differ.

\begin{theorem}[Stability for real point degrees]\label{th:space}
For each $d\ge2$ there is a constant $\delta_d>0$ with the following property.
Let $P$ be a spanning set of $n$ points in $\PP^d(\R)$.
If
\[
                         D(P)\le(c_d+\delta_d)n ,
\]
then $d$ is odd and $P$ is contained in the union of $(d+1)/2$ pairwise skew lines.
\end{theorem}

The proof gives $\log\log(1/\delta_d)=O(d)$.

In every even dimension $d$ it follows that $D>(c_d+\delta_d)n$ for every spanning set.
In odd dimension, if the lines in the conclusion carry $m_1,\ldots,m_{(d+1)/2}$ points, then each $m_i\ge2$ since $P$ spans, and
\[
                         D=n+1-\min_i m_i .
\]
Thus $D=c_dn+o(n)$ forces $m_i=2n/(d+1)+o(n)$ on every line.

In fact, for odd $d$ the minimum for every $n\ge d+1$ is
\[
                       n+1-\left\lfloor\frac{2n}{d+1}\right\rfloor .
\]
The lower bound follows by integrality from the complex bound.
Distributing the points as evenly as possible among the lines gives equality.
By Theorem~\ref{th:space}, for large $n$ the minimizers are exactly the configurations on $(d+1)/2$ pairwise skew lines spanning the space with $\min_i m_i=\lfloor 2n/(d+1)\rfloor$.

Projecting a spanning set generically down one dimension preserves all collinearities and creates none, as long as the target dimension is at least two.
The examples in dimension $d+1$ therefore give $D=c_{d+1}n+1$ for infinitely many $n$ in each even dimension $d$.
This suggests the following extension of Conjecture~\ref{conj:dirac}.

\begin{conjecture}[Even-dimensional Strong Dirac]\label{conj:even}
For each even $d\ge2$, every spanning set of $n$ points in $\PP^d(\R)$ satisfies
\[
                          D\ge c_{d+1}n-O_d(1)=\frac{d}{d+2}n-O_d(1).
\]
\end{conjecture}

The gain in the leading coefficient predicted by Conjecture~\ref{conj:even} is $c_{d+1}-c_d=2/((d+1)(d+2))$.

\subsection{Pseudolines}

The planar problem has a different extension if one keeps the order structure and allows the lines to bend.
Consider an arrangement of $n$ projective pseudolines in which each pair crosses once and no point belongs to every pseudoline. Write $D$ for the maximum number of vertices on one pseudoline. Lund, Purdy and Smith~\cite{LPS} constructed arrangements with $n=18j+7$ and $D\le8j+2$. Thus the bound $D\ge n/2-o(n)$ fails for pseudolines.

Dumitrescu~\cite{Dum} proved the weak Dirac conjecture for pseudolines, obtaining $D\ge n/845$ for large $n$. In recent preprints, Hughes proved that $D>0.321n+1$ in general~\cite{Hweak} and that $D>(1/3+10^{-5})n$ for sufficiently large $n$ if at most $n/200$ pseudolines pass through any vertex~\cite{Hsurplus}.

It therefore suffices to consider arrangements with a vertex of multiplicity greater than $n/200$ in the following question.

\begin{question}
Is there an absolute $\delta>0$ such that every sufficiently large nonconcurrent arrangement of $n$ real projective pseudolines has a pseudoline with at least $(1/3+\delta)n$ vertices?
\end{question}

\subsection{Outline of the proof}\label{sec:outline}

The complex example in the plane has a useful feature. Its points lie on the sides of a triangle, and every pair of points on different sides determines a line through a point on the third side. We will show that a sufficiently large real point set with $D$ close to $n/3$ would have to reproduce an approximate version of this pattern. The order on the real line rules out even this approximate version.

We prove Theorem~\ref{th:space} directly, treating all dimensions at once. The main argument occupies Sections~\ref{sec:cover}--\ref{sec:space} and proceeds in two stages. First, in Section~\ref{sec:cover}, we show that under the degree hypothesis a bounded number of lines together cover almost all the points. Then, in Sections~\ref{sec:triples} and~\ref{sec:space}, we show that every line containing a significant fraction of the points contains almost exactly $2n/(d+1)$ points. Sections~\ref{sec:gap}--\ref{sec:concentration} develop the tools needed for this argument.

In Section~\ref{sec:gap} we adapt the frame energy argument of Kroeker and Lund~\cite{KL}, who proved the degree bound $D\ge c_dn+1$. Their argument compares two estimates for the frame energy, which is the sum of squared inner products between unit representatives of distinct points. They obtain a lower bound by applying the Welch bound separately on each spanned line. We obtain an identity that retains the slack in each of these bounds, measuring how far the points on each line are from forming a tight frame in the corresponding vector plane. Here a frame of unit vectors is \emph{tight} if the orthogonal projections onto their directions sum to a scalar multiple of the identity on their span. For two points on a line this means that their representatives are perpendicular.

For the upper bound, Kroeker and Lund use a consequence of Barthe's radial isotropy theorem~\cite{Barthe} to bound the largest eigenvalue of the frame operator, possibly after contracting a subspace. Such a contraction may be necessary if too many points lie in a proper subspace. We show that near equality in the degree bound limits the extent of any such concentration, allowing us to choose coordinates in which the original point set is approximately isotropic.

In these coordinates, the two estimates for the frame energy must be nearly equal. Consequently, the points on most spanned lines form approximately tight frames, imposing strong restrictions on the angles between their unit representatives. We exploit this local isotropy in Sections~\ref{sec:concentration} and~\ref{sec:cover}, and return to the global isotropy of the point set in Section~\ref{sec:triples}.

In Section~\ref{sec:incidence} we collect two standard incidence bounds. The first is a strengthening of Beck's theorem due to de Zeeuw~\cite{dZ}, guaranteeing many lines containing exactly two or three points when no line contains a large fraction of the points. The second is a quantitative version of a theorem of Elekes and Szab\'o~\cite{ES} on collinear triples, which we deduce from an affine energy estimate of Petridis, Roche-Newton, Rudnev and Warren~\cite{PRNW} and an incidence bound of Rudnev and Shkredov~\cite{RS}.

In Section~\ref{sec:slopes} we consider a question that may be of independent interest. Given $n$ nearly horizontal lines and $n$ nearly vertical lines, how many points can lie on at least two lines of each family? If every line makes an angle of at most $\delta$ with its respective axis, we show that there are $O((\delta+1/\log n)n^2)$ such points. We give a construction showing that this bound is sharp up to a constant factor when $1/\log n\le\delta\le1$. A second construction, based on an example recorded by Konyagin and {\L}aba~\cite{KLa}, gives $n^{2-o(1)}$ such points for arbitrarily small positive $\delta$.

In Section~\ref{sec:concentration} we study the geometric consequences of the local isotropy estimates from Section~\ref{sec:gap}. Under these estimates, we use the intersection result proved in Section~\ref{sec:slopes} to show that if many points lie in a sufficiently small cap, then most of them lie on a single line. We then show that approximate isotropy on a line containing two, three or four points forces certain pairs of points to make angles close to $60^\circ$ or $90^\circ$. Finally, we use the geometry of angular bisectors to show that if many pairs of points make such angles, then many points must lie close to a proper subspace, unless many already lie in a small cap.

We begin the main argument in Section~\ref{sec:cover}. Suppose that $D\le(c_d+\delta_d)n$. Our goal is to cover almost all of the points by a bounded number of lines. We will need two estimates of this kind, at different scales. For suitable constants $k$ and $K=k^{180}$, we show that the first $k$ lines in order of decreasing size cover almost all the points, while the number of points missed by the first $K$ lines is small even compared with the average number of points on the first $k$ lines.

We use the quantitative Elekes--Szab\'o theorem of Section~\ref{sec:incidence} to show that, if many points remain outside the first $K$ lines, then almost every remaining point determines distinct lines with nearly all the points on the first $k$ lines. Consequently, once the first $k$ lines cover substantially more than $D$ points, very few points can remain outside the first $K$ lines.

The main difficulty is to show that a bounded number of lines together cover substantially more than $D$ points. We consider a sequence of scales $k_0,k_1,\ldots$, with $k_{i+1}=k_i^{180}$. Supposing that many points remain off the selected lines even at the largest scale, we work backwards through the sequence, keeping track of the remaining points near a vector subspace. At each step, either the number of points under consideration increases substantially, or the angle and concentration estimates of Section~\ref{sec:concentration} allow us to pass to a proper subspace while retaining a substantial fraction of the points. Since the dimension can drop at most $d$ times, after $O(d)$ steps we obtain a contradiction.

This iteration accounts for the double exponential dependence of $1/\delta_d$ on the dimension. Each successive scale is a fixed power of the preceding one, and we take $\delta_d$ to be an inverse power of the largest scale.

Having shown that almost all the points lie on a bounded number of lines, our next goal, in Sections~\ref{sec:triples} and~\ref{sec:space}, is to show that every line containing a significant fraction of the points contains approximately $2n/(d+1)$ points. This will essentially complete the proof. Indeed, since these lines together cover almost all the points and have few intersections, their number must be approximately $(d+1)/2$, forcing $d$ to be odd. A short additional argument shows that every point lies on one of these lines.

We first return to the frame energy estimates of Section~\ref{sec:gap}. Since almost all the points lie on the first $K$ lines, which we call the \emph{covering lines}, and the points on each sufficiently large covering line form an approximately tight frame, we can approximate the normalized global frame operator by a weighted sum of projections onto the vector planes of the covering lines. The weight of a line is essentially the fraction of the points it contains. Global isotropy then places strong restrictions on the sizes and intersections of the covering lines. In particular, no line contains substantially more than $2n/(d+1)$ points.

Suppose that a covering line $L$ contains a significant fraction of the points, but substantially fewer than $2n/(d+1)$. To keep the degrees small, almost every point $x$ on $L$ must belong to many collinear triples meeting three distinct covering lines. We call these \emph{transversal triples}, requiring each of the three points to lie on just one covering line. A simple counting argument shows that at most $K^2n$ transversal triples have noncoplanar covering lines. For each remaining triple through $x$, the other two covering lines therefore determine a pair of intersection points on $L$, possibly coincident. We show that, for most choices of $x$, almost all the transversal triples through $x$ determine the same pair.

We prove this by counting pairs of triples through $x$ that determine different pairs of intersections on $L$. Fix the covering lines and one further point of each triple. As $x$ varies on $L$, the two remaining points are related by a projectivity. The count uses two properties of projectivities of real projective lines. Two distinct projectivities agree on at most two points, and each preserves or reverses cyclic order.

After removing a small exceptional set of points, we find a triangle of covering lines with $L$ as one side. For each retained point on a side, the triples through it that we keep determine a common pair of distinct intersections $p,q$ on that side. These triples pair off nearly all the points on the other covering lines through $p$ with nearly all those on the other covering lines through $q$. The degree bound forces so many pairs that the total weight of the lines through each of $p,q$ is close to the maximum allowed by global isotropy. The bound on the weight of lines meeting a side allows at most two such points on that side. Since the two corners already have this property, the pair $p,q$ is the same for every retained point on the side.

Thus for \emph{every} retained point on either side other than $L$, all but a small fraction of the retained points on $L$ complete a collinear triple with a retained point on the remaining side. This is the approximate version of the complex example described at the beginning of the outline. We choose logarithmic coordinates on the three sides so that the coordinates of each such triple sum to zero. Taking a maximum on one of the two sides other than $L$ and a minimum on the other forces almost all the retained points on $L$ to have the same coordinate. Yet each value occurs at most twice.

\subhead{The role of the real field}
The frame energy argument of Section~\ref{sec:gap} has a complex analogue, but the geometric consequences of near equality differ over the two fields. For example, the four-point case of Lemma~\ref{lem:short} fails over $\C$. We also make substantial use of the order on the real line in Sections~\ref{sec:slopes} and~\ref{sec:pair}. Perhaps the simplest illustration is Lemma~\ref{lem:extremes}, which rules out even an approximate version of the configuration realized by the point set dual to the Fermat arrangement.

\section{Frame energy and point degrees}\label{sec:gap}

Let $P$ be a spanning set of $n$ points in $\PP^d(\R)$, where $d\ge2$, and write $r=d+1$. When $D$ is close to $c_dn+1$, we will choose projective coordinates in which we have strong control over the angles between points on spanned lines. This will be particularly useful for lines containing two, three or four points of $P$, as we will see in Section~\ref{sec:short}.

The planar case of the frame energy identity~\eqref{energy} below appears in de Borbon~\cite[Proposition~3.1]{dB}. For a weighted identity in arbitrary dimension when the global frame is tight, see de Borbon, Panov and Veselov~\cite[Lemma~6.11]{dBPV}. The quotient argument that recovers the degree bound in Proposition~\ref{prop:norm} also appears in de Borbon and Panov~\cite[proof of Proposition~14.1]{dBP}. We use the resulting estimate to normalize the original point set in the case of near equality.

\subsection{Frame energy and the local Welch bound}\label{sec:local-welch}

We use homogeneous coordinates throughout. For each $x\in P$, choose a unit vector $u_x\in\R^r$ representing $x$. The frame operators of $P$ and of the points on a spanned line $L$ are the sums of orthogonal projections
\[
 M=\sum_{x\in P}u_xu_x^{\mathsf T},\qquad
 M_L=\sum_{x\in P\cap L}u_xu_x^{\mathsf T}.
\]
The \emph{frame energy} of $P$ is
\[
 E=\sum_{\substack{x,y\in P\\x\ne y}}(u_x\cdot u_y)^2=\tr(M^2)-n.
\]
Define $E_L$ similarly for the points on $L$. Since each ordered pair of distinct points lies on a unique spanned line, we have $E=\sum_L E_L$.

Put $m_L=|P\cap L|$. The global frame is tight precisely when $M=(n/r)I_r$, and the frame on $L$ is tight precisely when $M_L=(m_L/2)I$ on the vector plane of $L$.
Since $M_L$ has rank two and trace $m_L$, the Welch bound~\cite{Welch} gives
\[
 E_L=\tr(M_L^2)-m_L\ge\frac{m_L^2}{2}-m_L.
\]
Kroeker and Lund~\cite{KL} use this inequality to obtain a lower bound on the frame energy. We will also need to understand the geometric meaning of near equality.

In an orthonormal basis of the vector plane of $L$, write $\theta_x$ for the angle of $u_x$ modulo $\pi$, and put
\[
 S_L=\sum_{x\in P\cap L}e^{2\mathrm i\theta_x}.
\]
The \emph{diagram vector} of a unit vector $(\cos\theta,\sin\theta)$ is $(\cos 2\theta,\sin 2\theta)$. Thus, identifying $\R^2$ with $\C$, $S_L$ is the sum of the diagram vectors of the unit representatives of the points on $L$. A spanning collection of unit vectors in $\R^2$ forms a tight frame if and only if its diagram vectors sum to zero (see Copenhaver et al.~\cite[Proposition~2.1]{Copenhaver}). We will use the following quantitative form of this observation.

Since $u_x$ has coordinates $(\cos\theta_x,\sin\theta_x)$ up to sign, the double-angle formulas give
\[
 M_L=\frac12\begin{pmatrix}
 m_L+\operatorname{Re}S_L & \operatorname{Im}S_L\\
 \operatorname{Im}S_L & m_L-\operatorname{Re}S_L
 \end{pmatrix}
\]
on the vector plane of $L$. The two eigenvalues are therefore $(m_L\pm|S_L|)/2$. In particular, $|S_L|$ is the difference between the two eigenvalues and is independent of the choice of orthonormal basis. Moreover,
\[
 E_L=\tr(M_L^2)-m_L=\frac{m_L^2}{2}-m_L+\frac{|S_L|^2}{2}.
\]
Thus $|S_L|^2/2$ is exactly the slack in the local Welch bound. For example, if $P\cap L=\{x,y\}$, then $|S_L|=2|u_x\cdot u_y|$.

Summing over the spanned lines and using
\[
 \sum_L m_L(m_L-1)=n(n-1),\qquad
 \sum_L m_L=\sum_{x\in P}\deg_P(x),
\]
we obtain
\[
 2E=n(n-1)-\sum_{x\in P}\deg_P(x)+\sum_L|S_L|^2.
\]
On the other hand, since $\tr M=n$,
\[
 E=\frac{n^2}{r}-n+\tr\left(\left(M-\frac nr I_r\right)^2\right).
\]
Combining these two expressions and recalling that $c_d=1-2/r$ gives the identity
\begin{equation}\label{energy}
 \sum_L|S_L|^2
 =\sum_{x\in P}\bigl(\deg_P(x)-c_dn-1\bigr)
   +2\tr\left(\left(M-\frac nr I_r\right)^2\right).
\end{equation}
If $M=(n/r)I_r$, the sum of the squared differences of the local eigenvalues is exactly the total excess of the degrees over $c_dn+1$. We next show how to make $M$ close to this scalar matrix when $D$ is small.

\subsection{Choosing projective coordinates}\label{sec:radial}

As we saw in Section~\ref{sec:local-welch}, the identity~\eqref{energy} takes a particularly simple form when $M=(n/r)I_r$. However, a concentration of points in a subspace can prevent such a normalization. Indeed, if $M=(n/r)I_r$, taking the trace on a $j$-dimensional vector subspace shows that it contains at most $jn/r$ representatives.

Kroeker and Lund~\cite[Lemma~2.1]{KL} obtain an upper bound on the eigenvalues of the frame operator from upper bounds on the numbers of vectors in subspaces. We use a complementary result, obtaining a lower bound on the eigenvalues from lower bounds on the numbers of vectors outside subspaces. This formulation is particularly convenient for the contraction argument in Section~\ref{sec:contraction}. We deduce it from Barthe's weighted radial isotropy theorem~\cite{Barthe}. We allow repetitions because they arise on passing to a quotient.

\begin{lemma}\label{lem:frame}
Let $v_1,\ldots,v_m$ be nonzero vectors in $\R^q$, with repetitions allowed, and let $0<s\le m/q$.
Suppose that for every nonzero proper subspace $F$ of $\R^q$, strictly more than $s(q-\dim F)$ of the vectors lie outside $F$.
There is an invertible linear map $A$ such that the vectors $u_i=Av_i/\norm{Av_i}$ satisfy
\[
                      M=\sum_{i=1}^m u_i u_i^{\mathsf T}\succeq sI_q .
\]
If $s=m/q$, then $M=sI_q$.
\end{lemma}
\begin{proof}
The vectors span $\R^q$ by hypothesis. For $J\subseteq[m]$ write $r(J)=\dim\operatorname{span}\{v_i:i\in J\}$ and $c(J)=\sum_{i\in J}c_i$. The basis polytope of the vector matroid is
\[
 B=\{c\in\R_{\ge0}^m:c([m])=q,\quad c(J)\le r(J)\text{ for all }J\subseteq[m]\}.
\]
By Barthe's theorem, for every $c$ in the relative interior of $B$ there is an invertible $A$ such that $\sum_i c_i u_i u_i^{\mathsf T}=I_q$, with $u_i$ as above. For the description of $B$ and this form of the theorem see Artstein-Avidan, Kaplan and Sharir~\cite[Proposition~2.2, Lemma~2.6 and Proposition~2.7]{AKS}. Thus it suffices to find such a $c$ with $c_i\le1/s$ for all $i$, since then $I_q\preceq M/s$.

If $s=m/q$, take $c_i=q/m$. For each nonempty proper $J\subset[m]$ we have $c(J)<r(J)$ by applying the hypothesis to the span of the indexed vectors when $r(J)<q$, and by $|J|<m$ otherwise. Thus $c$ is in the relative interior of $B$ and $M=sI_q$.

If $s<m/q$, increase $s$ slightly to $t<m/q$ preserving the hypothesis. This is possible since only finitely many counts and dimensions occur. Choose $0\le c_i\le1/t$ maximizing $c([m])$ subject to $c(J)\le r(J)$ for all $J\subseteq[m]$.

Call $J$ tight if $c(J)=r(J)$. By submodularity of rank, the union of two tight sets is tight. Let $J$ be the union of all tight sets. For $i\notin J$ we must have $c_i=1/t$, since otherwise we could increase $c_i$. If $r(J)<q$, the hypothesis with $t$ in place of $s$ gives
\[
 c([m])=r(J)+\frac{m-|J|}{t}>q,
\]
a contradiction. For $J=\varnothing$ the strict inequality follows from $t<m/q$. Hence $r(J)=q$ and $c\in B$. Since $1/t<1/s$, moving $c$ a sufficiently small distance towards any relative interior point of $B$ gives a relative interior point with every coordinate at most $1/s$.
\end{proof}

\subsection{The degree bound and near equality}\label{sec:contraction}

We adapt the contraction argument of Kroeker and Lund~\cite[Section~3]{KL}. We first recover their degree bound by applying Lemma~\ref{lem:frame} in a quotient. Near equality will then allow us to apply the lemma to $P$ itself.

\begin{proposition}\label{prop:norm}
Every set $P$ of $n$ points spanning $\PP^d(\R)$ satisfies $D\ge c_dn+1$. If $D\le(c_d+\eps)n$ with $0<\eps\le1/(2r^2)$, then there are projective coordinates in which
\begin{equation}\label{eq:norm}
 \norm{M-(n/r)I_r}\le r^2\eps n,\qquad
 \sum_L|S_L|^2\le2\eps n^2,
\end{equation}
where the norm is the operator norm.
\end{proposition}
\begin{proof}
For a vector subspace $F\subseteq\R^r$, write $n_F=|P\cap\PP(F)|$, taking $n_{\{0\}}=0$.
Set
\[
          T=\min_{F\subsetneq\R^r}\frac{n-n_F}{r-\dim F}\le n/r .
\]
Thus $T$ is the minimum number of points outside a proper subspace per remaining dimension. We will show that $D\ge n+1-2T$, so that $D$ exceeds $c_dn+1$ by at least $2(n/r-T)$.

Choose a minimizer $F$ of largest dimension.
The $m=n-n_F$ points outside $\PP(F)$ give a multiset of nonzero vectors in the quotient of dimension $q=r-\dim F$.
Every nonzero proper subspace of dimension $j$ in the quotient contains strictly fewer than $Tj$ vectors.
Otherwise its inverse image would give a smaller ratio or a larger minimizer.
Since $T=m/q$, Lemma~\ref{lem:frame} with $s=T$ gives unit representatives $w_x$ in the quotient with $\sum w_xw_x^{\mathsf T}=T I_q$.

For each original spanned line $L$, let $k$ count its points outside $\PP(F)$. We claim that
\[
    k(m_L-2)\ \le\
     2\sum_{\substack{x,y\in(P\cap L)\setminus\PP(F)\\x\ne y}}(w_x\cdot w_y)^2 .
\]
If $k=m_L$, the local frame $\sum_{x\in P\cap L} w_xw_x^{\mathsf T}$ has rank at most two and trace $k$.
Its squared Frobenius norm is at least $k^2/2$, giving the claim after removal of the diagonal.
If $k=m_L-1$, all the quotient points from $L$ coincide, and the right side is $2k(k-1)$.
The remaining case has $k=0$.

Summing over original lines counts every ordered pair of distinct points outside $\PP(F)$ once, even if some of the projected lines coincide.
Since $\sum_{L\ni x}(m_L-2)=n-1-\deg_P(x)$, we obtain
\[
 m(n-1-D)\le \sum_{x\in P\setminus\PP(F)}(n-1-\deg_P(x))
      \le 2\big(\tr((T I_q)^2)-m\big)=2m(T-1).
\]

Consequently $D\ge n+1-2T\ge c_dn+1$.

If $D\le(c_d+\eps)n$, the same inequality gives $T\ge n/r-\eps n/2$. Apply Lemma~\ref{lem:frame} directly to representatives of $P$ with $q=r$ and $s=n/r-\eps n$. The subspace condition holds since $s<T$. In the resulting coordinates $Q=M-sI_r$ is positive semidefinite with $\tr Q=r\eps n$. Hence
\[
 \tr\big((M-(n/r)I_r)^2\big)
   =\tr(Q^2)-r\eps^2 n^2\le r(r-1)\eps^2 n^2 .
\]
This gives the norm bound in~\eqref{eq:norm}. By~\eqref{energy},
\[
 \sum_L|S_L|^2\le\eps n^2+2r(r-1)\eps^2n^2\le2\eps n^2 .\qedhere
\]
\end{proof}

The two estimates in~\eqref{eq:norm} play different roles. In Sections~\ref{sec:concentration} and~\ref{sec:cover} we use the second estimate to control angles on spanned lines and show that a bounded number of lines cover almost all the points. In Section~\ref{sec:triples} we combine both estimates to show that the weighted sum of the orthogonal projections onto the vector planes corresponding to these lines is close to a scalar multiple of the identity. This places strong restrictions on both the sizes of the lines and the ways in which they intersect.

\section{Incidence bounds}\label{sec:incidence}

We collect two incidence bounds that we will use to find lines covering almost all the points. All implied constants in this section are absolute.

To extract information about angles from a large set of points we will need many lines containing very few of them. The following strengthening of Beck's theorem~\cite{Beck} is due to de Zeeuw~\cite[Corollary~2.3]{dZ}. The planar case suffices, since a generic projection preserves collinearities and creates none.

\begin{lemma}\label{lem:low}
Let $U$ be a set of $m\ge4$ real projective points with fewer than $2m/3$ on any line. At least $m^2/18$ lines contain exactly two or three points of $U$.
\end{lemma}

Our second bound concerns collinear triples. Suppose we join a point off two fixed lines to points on those lines, excluding their intersection if they meet. Two of the resulting lines coincide precisely when the three points are collinear. We will count such triples in Section~\ref{sec:structure} to estimate the number of distinct lines. We adapt the proof of Petridis, Roche-Newton, Rudnev and Warren~\cite[Corollary~2.4]{PRNW} to obtain a quantitative version of a theorem of Elekes and Szab\'o~\cite[Theorem~5.1]{ES}.

\begin{lemma}\label{lem:trans}
Let $L_1,L_2$ be distinct lines in a real projective space. Let $X\subseteq L_1\setminus L_2$, $Y\subseteq L_2\setminus L_1$ and let $B$ be a set of points off both lines. Suppose that each of $X,Y,B$ has at most $n$ points and that no line contains more than $m$ points of $B$, where $1\le m\le n$. The number of collinear triples in $X\times Y\times B$ is
\[
 O\bigl(n^2(m/n)^{1/12}\bigr).
\]
\end{lemma}
\begin{proof}
Choose two additional points on each line away from the other line. Project generically to the plane, preserving distinctness and all collinearities among these and the given points, and creating none. Send the intersection of the projected lines to infinity, keeping all given points finite, and choose coordinates in which
$X=\{(0,s):s\in S\}$ and $Y=\{(1,t):t\in T\}$.
A point $(p,q)\in B$ completes a triple precisely when
\[
                        t=(1-1/p)s+q/p .
\]
Thus we count incidences of $S\times T$ with the graphs of at most $n$ invertible affine maps $g(s)=g_1s+g_2$. Write $\mathcal L$ for this family. The map $(p,q)\mapsto(1-1/p,q/p)$ is projective, so no line contains more than $m$ parameter points $(g_1,g_2)$.

Let $E$ count quadruples $(g,h,u,v)\in\mathcal L^4$ satisfying $g^{-1}h=u^{-1}v$. The affine energy bound of Petridis, Roche-Newton, Rudnev and Warren~\cite[Theorem~2.1]{PRNW}, with $m$ bounding collinearity both on vertical lines and on arbitrary lines, gives
\[
 E\ll m^{1/2}n^{5/2}+mn^2\ll m^{1/2}n^{5/2}.
\]
The incidence bound of Rudnev and Shkredov~\cite{RS}, in the form of~\cite[Theorem~1.1]{PRNW}, now gives
\[
 I(S\times T,\mathcal L)\ll n^{3/2}(E^{1/6}+1)\ll n^2(m/n)^{1/12}.\qedhere
\]
\end{proof}

\section{Simultaneous crossings in two families of lines}\label{sec:slopes}

Consider $n$ lines making angles less than $45^\circ$ with the horizontal and $n$ making angles less than $45^\circ$ with the vertical. Each of the $n^2$ pairs consisting of one line from each family meets in a unique point. How many distinct points are crossings within both families at once?

We prove a bound that may be of independent interest. Up to an additive error of order $n^2/\log n$, the bound is linear in the width of the two ranges of slopes, and a grid construction shows that this dependence is best possible. In Section~\ref{sec:caps} we will apply the bound to points in a small cap by means of a planar projection and duality.

\begin{theorem}\label{th:crossings}
Let $n\ge2$ and $\delta\ge0$. Let $\mathcal H$ and $\mathcal V$ each consist of at most $n$ distinct lines in the real affine plane, respectively of the forms
\[
 y=ax+b,\qquad x=cy+d,\qquad |a|,|c|\le\delta .
\]
The number of points lying on at least two lines of each family is at most
\[
                  32\left(\delta+\frac{1}{\log n}\right)n^2,
\]
where $\log$ denotes the natural logarithm.
\end{theorem}
\begin{proof}
We may add lines so that each family has exactly $n$ lines. Call the points being counted \emph{events}. Give each line two copies, low and high. We refer to copies of lines in $\mathcal H$ and $\mathcal V$ as horizontal and vertical, respectively.

At each event designate two lines from each family. In each pair use the low copy of the line with smaller slope parameter ($a$ or $c$) and the high copy of the other. A line can have the smaller slope parameter at one event and the larger at another. Using two copies lets us discard the two roles independently.

In each family form a graph on the copies, with an edge joining the two designated copies at each event. It is bipartite with parts low and high, and simple since two lines meet at most once. Whenever we restrict the families, we keep only events with all four designated copies present and use just their edges in both graphs.

The key step in the induction is to find a cut leaving all the designated events of each vertical copy on one side. We then use the order of the horizontal copies at the cut to discard some of them on each side while losing few events.

\subhead{Induction}
For any choice of $u\ge1$ horizontal and $v\ge1$ vertical copies, we claim that the number of retained events is at most
\[
 uv f(u+v),\qquad f(t)=6\delta+\frac{8}{\log(4t)} .
\]
Taking $u=v=2n$ gives at most $4n^2(6\delta+8/\log(16n))$ events, as required.

Suppose otherwise and choose a counterexample minimizing $t=u+v$. Write $\lambda=f(t)$. There are more than $\lambda uv$ events but at most $\min(u^2,v^2)/4$ by bipartiteness. In particular $\lambda<1/4$. By minimality, restricting to $u',v'\ge1$ copies with $t'=u'+v'<t$ leaves at most
\begin{equation*}\tag{*}\label{eq:cut}
 u'v'f(t')\le\lambda u'v'+\tfrac18\lambda^2\min(u',v')(t-t')
\end{equation*}
events. Indeed, $x\mapsto f(1/x)$ is concave for $0<x\le1/2$, since its second derivative has the sign of $2-\log(4/x)$. Its tangent at $1/t$ gives
\[
 f(t')-f(t)\le \frac{8(t-t')}{t'\log^2(4t)} .
\]
Now $8/\log^2(4t)\le\lambda^2/8$ and $u'v'/t'\le\min(u',v')$, giving~\eqref{eq:cut}. Deleting one copy and applying~\eqref{eq:cut} shows that every vertical copy has degree at least $\lambda u/2$ and every horizontal copy at least $\lambda v/2$.

\subhead{Finding a gap}
Consider the smallest axis-parallel rectangle containing the retained events, of width $W_x$ and height $W_y$. There is more than one event since $u,v\ge2$ and $\lambda uv\ge 8t/\log(4t)>1$. Interchange the axes and families if necessary so that $uW_x\ge vW_y$.

Each vertical copy determines an interval spanned by the first coordinates of its designated events. Its length is at most $\delta W_y$. Enlarge each interval by $\delta W_y$ at both ends. Copies that are adjacent in the graph have intersecting intervals since they share an event. Thus each original interval lies in the enlarged interval of every neighbor. The enlarged intervals therefore cover the original union with multiplicity at least $\lambda u/2$, so the length of this union is at most
\[
 \frac{3v\delta W_y}{\lambda u/2}\le\frac{6\delta}{\lambda} W_x<W_x .
\]
Hence there is a gap in the union of the original intervals between the extreme first coordinates of the events. Cut vertically through this gap. Each vertical copy now has all its events on one side. Let $b,c$ count the vertical copies on the left and right, respectively. Both are at least two since each side contains an event. Start with all $u$ horizontal copies on each side.

\begin{samepage}
\subhead{Splitting the families}
Deleting $p$ low horizontal copies on the left and $q$ high horizontal copies on the right reduces the leading term in the induction bound by $\lambda(pb+qc)$. We will lose at most $pq$ events. Since
\[
 \lambda(pb+qc)-pq=\lambda^2bc-(p-\lambda c)(q-\lambda b),
\]
the net reduction is at least $\lambda^2bc$ when either factor first becomes nonnegative.
\end{samepage}

Select horizontal copies one at a time from top to bottom at the cut, breaking ties arbitrarily. Let $p,q$ count the selected low and high copies, respectively. Stop as soon as $p\ge\lambda c$ or $q\ge\lambda b$. This is possible since $\lambda(b+c)=\lambda v<u/4$. Delete the selected low copies on the left and the selected high copies on the right. See Figure~\ref{fig:cut}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.88cm,y=.72cm,font=\footnotesize]
 \definecolor{ochre}{HTML}{983C14}
 \draw[densely dashed,black!65] (0,-.4)--(0,2.5) node[above]{cut};
 \draw[black!50] (-4.32,-.23)--(-3.68,2.49) (-3.68,-.23)--(-4.32,2.49);
 \draw[black!50] (4.32,-.23)--(3.68,2.49) (3.68,-.23)--(4.32,2.49);
 \draw[line width=1.1pt,ochre] (-5.6,1.29)--(0,.73);
 \draw[line width=.9pt,link] (-5.6,.69)--(0,2.23);
 \draw[line width=1.1pt,ochre] (0,.41)--(5.6,1.418);
 \draw[line width=.9pt,link] (0,1.85)--(5.6,.842);
 \foreach \y in {.41,.73,1.85,2.23} {\fill (0,\y) circle (1.55pt);}
 \foreach \x in {-4,4} {\fill (\x,1.13) circle (2pt);}

 \node[ochre,below] at (-2.3,.96) {removed};
 \node[ochre,below] at (2.3,.824) {removed};
 \node[link,above] at (-2.3,1.5975) {partner};
 \node[link,above] at (2.3,1.436) {partner};
 \node[below] at (-4,-.22) {left event};
 \node[below] at (4,-.22) {right event};
\end{tikzpicture}
\caption{At either lost event the partner lies above the removed copy at the cut. Lines are drawn only on the side of the event they illustrate.}\label{fig:cut}
\end{figure}

At a lost event on the left, the deleted copy has smaller slope than its partner, so its partner is higher at the cut and was also selected. The same holds on the right with slopes reversed. Thus each lost event corresponds to a distinct pair of selected copies, one low and one high, so at most $pq$ events are lost.

On the left we retain $u-p$ horizontal and $b$ vertical copies. Since $p\le\lceil\lambda c\rceil\le c$ and $p<u$, the error term in~\eqref{eq:cut} is at most $\lambda^2 b(c+p)/8\le\lambda^2bc/4$, and similarly on the right. Applying~\eqref{eq:cut} on both sides and adding back the lost events gives
\[
 \lambda uv < pq+\lambda\big((u-p)b+(u-q)c\big)+\tfrac12\lambda^2bc .
\]
By the identity above and our stopping rule, $\lambda(pb+qc)-pq\ge\lambda^2bc$. Thus the right side is at most $\lambda uv-\tfrac12\lambda^2bc$, a contradiction.
\end{proof}

\subhead{Dependence on the slope bound}
For $0<\delta\le1$, put $q=\lceil\delta^{-1/2}\rceil$ and $m=\lfloor n/(2q+6)\rfloor$. Take all lines through points of the grid $\{1,\ldots,m\}^2$ parallel to $(q,1)$ or $(q+1,1)$, and do the same for the two perpendicular directions. Each direction requires at most $(q+2)m$ lines, as one sees by counting the values of $x-qy$, $x-(q+1)y$, $qx+y$ and $(q+1)x+y$ on the grid. Thus each family has at most $n$ lines.

Rotate the plane so that the first direction is horizontal. The absolute slope of the second direction is $1/(q^2+q+1)\le\delta$, and the same bound holds for the absolute reciprocal slopes in the perpendicular family. All $m^2$ grid points are simultaneous crossings. Since $2q+6\le10/\sqrt{\delta}$, this gives $\Omega(\delta n^2)$ crossings whenever $n\sqrt{\delta}\ge20$.

Thus Theorem~\ref{th:crossings} gives the correct order of magnitude for $1/\log n\le\delta\le1$ as $n$ tends to infinity.

\subhead{Arbitrarily small slopes}
For every $\delta>0$, however small relative to $n$, we can obtain at least $n^2\exp(-O(\sqrt{\log n}))$ simultaneous crossings. In particular, one cannot replace the bound in Theorem~\ref{th:crossings} by $O(\delta n^2+n^{2-\eps})$ for any fixed $\eps>0$. To obtain a set $A$ for which both $A+A$ and $A+MA$ are small, we use an example that Ben Green pointed out to Konyagin and {\L}aba~\cite[Remark~2 after Corollary~3.7]{KLa}.

For sufficiently large $n$, put $h=\lfloor\sqrt{\log_2 n}\rfloor-1$ and $k=2^h$. Choose a transcendental number $M>\max\{1,\delta^{-2}\}$ and let
\[
 A=\left\{\sum_{i=0}^{h-1}a_iM^i: a_i\in\{0,\ldots,k-1\}\right\}.
\]
Through each point $(x,\sqrt M\,y)$ with $x,y\in A$ take the four lines
\[
 \begin{array}{ll}
 Y=\sqrt M\,y, & Y+X/\sqrt M=(x+My)/\sqrt M,\\
 X=x,          & X+Y/\sqrt M=x+y .
 \end{array}
\]
The two lines in the first row belong to $\mathcal H$ and those in the second to $\mathcal V$, since $1/\sqrt M<\delta$. Transcendence gives $|A|=k^h$. Counting possible coefficients gives $|A+A|\le(2k)^h$ and $|A+MA|\le k^2(2k)^{h-1}$, since in the latter sum the two end coefficients each have only $k$ choices. Thus each family contains at most $2^{h^2+2h}\le n$ lines. All $|A|^2=2^{2h^2}$ grid points are simultaneous crossings, as claimed.

It would be interesting to determine the correct order of magnitude when $\delta=o(1/\log n)$.

\section{Angles and concentration in projective space}\label{sec:concentration}

We will use two consequences of near equality in the local Welch bounds. A set of points in a sufficiently small cap must either be small or have many points on a line. On the other hand, a line containing only a few points often gives a pair at an angle close to $60^\circ$ or $90^\circ$. We show that many such pairs force concentration near a hyperplane unless there is already concentration in a small cap.

We work in $\PP^{r-1}(\R)$ and write $u_x$ for a unit representative of $x$. For a vector subspace $W\subseteq\R^r$, let $\operatorname{dist}(x,W)$ be the length of the component of $u_x$ perpendicular to $W$. For two projective points put
\[
 \operatorname{dist}(x,y)=\sqrt{1-(u_x\cdot u_y)^2}.
\]
This is the sine of the angle between the points, or equivalently the operator norm of the difference of the orthogonal projections onto their spans. A cap of radius $\rho$ about $x$ consists of all $y$ with $\operatorname{dist}(x,y)\le\rho$.

\subsection{Small caps}\label{sec:caps}

Two points close together on a line contribute nearly the same term to the sum $S_L$ of Section~\ref{sec:local-welch}. If $|S_L|$ is small, there must be two more points on the line far from the first two. We will show that too many such lines would give more simultaneous crossings in the plane than Theorem~\ref{th:crossings} allows.

\begin{lemma}\label{lem:cap}
Let $P$ be a set of $n$ points in $\PP^{r-1}(\R)$, where $r\ge3$. For each line $L$ spanned by $P$, let
\[
 S_L=\sum_{x\in P\cap L}e^{2\mathrm i\theta_x},
\]
where $\theta_x$ is the angle of a representative of $x$ in an orthonormal basis of the vector plane of $L$. Suppose that
\[
 0<\sigma\le \frac{1}{1000\sqrt r},\qquad
 n^{\sigma^{15}}\ge\sigma^{-2},\qquad
 \sum_L |S_L|^2\le \frac{\sigma^2 n^2}{200}.
\]
If a set $U\subseteq P$ of at least $\sigma n$ points lies in a cap of radius $\sigma^{32}$, then at least two-thirds of the points of $U$ are collinear.
\end{lemma}
\begin{proof}
Put $\rho=\sigma^{32}$ and let $p$ be the center of the cap, with unit representative $u_p$. Suppose that every line contains fewer than $2|U|/3$ points of $U$. Since $|U|\ge\sigma n\ge4$, Lemma~\ref{lem:low} gives at least $|U|^2/18\ge\sigma^2 n^2/18$ lines spanned by $U$. At most $\sigma^2 n^2/50$ of these have $|S_L|\ge1/2$.

Each remaining line $L$ contains at least two points of $P$ at distance at least $1/4$ from $p$. Indeed, fix a point $x\in U\cap L$ and choose an orthonormal basis for the corresponding vector plane so that $\theta_x=0$. Then
\[
 |S_L|\ge \operatorname{Re}S_L
 =\sum_{y\in P\cap L}\bigl(1-2\operatorname{dist}(x,y)^2\bigr).
\]
The point $x$ and a second point of $U\cap L$ each contribute at least $1-8\rho^2$, since their distance apart is at most $2\rho$. All points within distance $1/4$ of $p$ are within distance $1/4+\rho$ of $x$ and contribute positively, and each other point contributes at least $-1$. If there were at most one such other point, we would have $|S_L|\ge 2(1-8\rho^2)-1>1/2$, a contradiction.

\subhead{Projection to the plane}
Mark two points of $U$ and two distant points of $P$ on each such line. We choose the first coordinate of the projection to vanish at the cap center, so that in the dual plane the cap points give lines of slope $O(\sqrt r\,\rho)$. For a positive fraction of the marked lines, both distant points will give dual lines of reciprocal slope $O(\sqrt r)$. Rescaling the horizontal coordinate by setting $X'=\sqrt\rho\,X=\sigma^{16}X$ balances these bounds.

Use a linear map to $\R^3$ with rows $f,g,h$. Take $f$ uniform in the cube $[-1,1]^{r-1}$ in orthonormal coordinates on $u_p^\perp$, and $g,h$ independently uniform in the balls of radius $1/2$ about $u_p$ and $0$, respectively. Almost surely the map preserves the ranks of all subsets of at most three representatives. Indeed $f$ almost surely does not vanish identically on any relevant space of dimension two or three, and the other two rows have densities on $\R^r$.

A distant vector $u$ has a coordinate in $u_p^\perp$ of magnitude at least $1/(4\sqrt r)$. Conditioning on the other coordinates of $f$ shows that
\[
       \Pr\bigl(|f\cdot u|<1/(100\sqrt r)\bigr)\le 1/25.
\]
Thus, by averaging, we may fix a map preserving these ranks for which at least half the marked lines satisfy $|f\cdot u|\ge1/(100\sqrt r)$ at both distant points. Dualize each marked point on these retained lines to
\[
                 (f\cdot u)X+(g\cdot u)Y+h\cdot u=0 .
\]
At cap points $|g\cdot u|\ge1/3$ and $|f\cdot u|\le\sqrt r\,\rho$. At the retained distant points $|g\cdot u|\le3/2$. After the rescaling, the respective bounds on $|dY/dX'|$ and $|dX'/dY|$ are at most $150\sqrt r\,\sigma^{16}<\sigma^{15}$.

Each retained line gives a concurrence of two lines of each kind. This concurrence is finite because the two slope ranges are disjoint, and distinct retained lines give distinct concurrences since the projection creates no new collinearities. Thus we have at least
\[
 \frac12\left(\frac1{18}-\frac1{50}\right)\sigma^2n^2
 >\frac{\sigma^2n^2}{100}
\]
simultaneous crossings. Since $\sigma^{15}\log n\ge2\log(1/\sigma)>1$, Theorem~\ref{th:crossings} with $\delta=\sigma^{15}$ gives at most
\[
 32\left(\sigma^{15}+\frac{1}{\log n}\right)n^2
 \le64\sigma^{15}n^2<\frac{\sigma^2 n^2}{100},
\]
a contradiction.
\end{proof}

\subsection{Angles on short lines}\label{sec:short}

The next two lemmas concern pairs of points $x,y$ satisfying
\begin{equation}\label{eq:angles}
             \min\big\{|u_x\cdot u_y|,\ \big||u_x\cdot u_y|-1/2\big|\big\}\le w .
\end{equation}
For small $w$, the angle between such points is close to $60^\circ$ or $90^\circ$. Lemma~\ref{lem:short} shows how to find such pairs on short lines, while Lemma~\ref{lem:drop} shows that sufficiently many such pairs force concentration near a proper subspace unless many points already lie in a small cap.

In Section~\ref{sec:residual}, Lemma~\ref{lem:low} will give us lines containing two or three points of a subset $U$ of $P$. The sum $S_L$ also counts contributions from points of $P$ on $L$ outside $U$. We can allow one such point, provided that both points of the pair we find lie in $U$.

\begin{lemma}\label{lem:short}
Let $X$ consist of two, three or four points on a real projective line $L$. Let $Y\subseteq X$ contain at least two points and omit at most one point of $X$. For $x\in X$ let $\theta_x$ be the angle of its unit representative $u_x$ in an orthonormal basis of the vector plane of $L$. If $0<w\le1$ and
\[
             \left|\sum_{x\in X}e^{2\mathrm i\theta_x}\right|\le w^3,
\]
then some distinct $x,y\in Y$ satisfy~\eqref{eq:angles}.
\end{lemma}
\begin{proof}
Write $X=\{x_1,\ldots,x_m\}$, listing the points of $Y$ first, and put $z_j=e^{2\mathrm i\theta_{x_j}}$. Since $|z_j+z_k|=2|u_{x_j}\cdot u_{x_k}|$, the two-point case is immediate. With three points,
\[
 \big||z_1+z_2|-1\big|\le |z_1+z_2+z_3|\le w^3,
\]
since $|z_3|=1$.

With four points the first three belong to $Y$. Since each $z_j$ has modulus one, expanding gives
\[
 |z_1+z_2+z_3|^2-1=(z_1+z_2+z_3)(\bar z_1+\bar z_2+\bar z_3)-1
 =\frac{(z_1+z_2)(z_1+z_3)(z_2+z_3)}{z_1z_2z_3}.
\]
Since $\big||z_1+z_2+z_3|-1\big|\le w^3$, the left side has absolute value at most $3w^3$. Thus one of the three factors in the numerator has absolute value at most $3^{1/3}w<2w$, as required.
\end{proof}

\subhead{Remark}
Over $\C$, the natural analogue of Lemma~\ref{lem:short} replaces the absolute value of the doubled-angle sum by the difference between the two eigenvalues of the Hermitian frame operator. This analogue fails for four points. Indeed, let $\omega$ be a primitive cube root of unity and consider the four unit vectors
\[
 (1,0),\qquad \frac{1}{\sqrt3}(1,\sqrt2\,\omega^j),\quad j=0,1,2.
\]
Their frame operator is $2I$, so equality holds in the local Welch bound, yet the absolute value of the inner product of any two distinct vectors is $1/\sqrt3$. These four points form a regular tetrahedron under the usual identification of $\PP^1(\C)$ with the sphere.

\subsection{Approximate angles and bisectors}\label{sec:bisectors}

In fixed projective coordinates, the points making equal angles with two distinct points $x,x'$ lie on one of two hyperplanes, their angular bisectors. We use a robust version of this observation.

\begin{lemma}\label{lem:drop}
Let $0<\rho\le1$ and $0<w\le\rho/10$. Let $U$ be a set of $m\ge1$ points in $\PP^{r-1}(\R)$ with unit representatives $u_x$. Suppose every cap of radius $\rho$ contains at most $10^{-5}m$ points of $U$, and every $u_x$ lies within distance $w$ of a vector subspace $W\subseteq\R^r$. If at least $m^2/30$ unordered pairs of distinct points $x,y\in U$ satisfy~\eqref{eq:angles}, then at least $10^{-5}m$ of the representatives lie within distance $10w/\rho$ of a proper vector subspace of $W$.
\end{lemma}
\begin{proof}
For some $a\in\{0,1/2\}$, at least $m^2/60$ pairs satisfy $\big||u_x\cdot u_y|-a\big|\le w$. Join these pairs in a graph. By Cauchy--Schwarz the number of ordered triples $(x,x',y)$ with $y$ adjacent to both $x,x'$ is $\sum_y\deg(y)^2\ge m^3/900$. For each $x$ there are at most $10^{-5}m$ choices of $x'$ at distance at most $\rho$, including $x$ itself. These pairs account for at most $10^{-5}m^3$ triples. Some pair at distance greater than $\rho$ therefore has at least $m/1800$ common neighbors.

For each such neighbor $y$, the absolute values of $u_x\cdot u_y$ and $u_{x'}\cdot u_y$ differ by at most $2w$. Thus for one choice of sign, $v=u_x\pm u_{x'}$ satisfies $|v\cdot u_y|\le 2w$ for at least $m/3600$ of the neighbors. Moreover, $\norm v\ge\operatorname{dist}(x,x')>\rho$.

Project $v$ orthogonally to $W$, obtaining a vector $v'$ of norm at least $\rho-2w$. Since $\norm{v-v'}\le2w$, we have $|v'\cdot u_y|\le4w$ for each of these neighbors. The distance of each such $u_y$ from $W\cap(v')^\perp$ is at most
\[
                      w+\frac{4w}{\rho-2w}\le 10w/\rho,
\]
as required.
\end{proof}

\section{Covering almost all the points}\label{sec:cover}

We now begin the proof of Theorem~\ref{th:space}. For the remainder of the paper, let $P$ be a set of $n$ points spanning $\PP^d(\R)$, where $d\ge2$, and suppose that
\[
                         D\le(c_d+\delta_d)n ,
\]
with $\delta_d$ chosen below. Recall that $r=d+1$ and $c_d=1-2/r$. Put
\[
                 \sigma=10^{-6r},\qquad s=2000r .
\]
For a sufficiently large absolute integer $C$, put
\begin{equation}\label{eq:K}
\begin{gathered}
 k_0=C\sigma^{-2},\qquad k_{i+1}=k_i^{180},\\
 k=k_{s+1},\qquad K=k_{s+2}=k^{180},\qquad \delta_d=K^{-100}.
\end{gathered}
\end{equation}
Since $\log K=180^{s+2}\log k_0$ and $\log k_0=O(r)$, we have $\log\log(1/\delta_d)=O(d)$.

By Proposition~\ref{prop:norm}, we have $1\le D-c_dn\le\delta_dn$, so
\begin{equation}\label{eq:near}
                 n\ge K^{100},\qquad D\le(c_d+\delta_d)n .
\end{equation}
Fix projective coordinates satisfying~\eqref{eq:norm} with $\eps=\delta_d$.

Our goal in this section is to show that almost all the points of $P$ lie on a bounded number of lines. List the spanned lines $L_i$ in nonincreasing order of size $m_i=|P\cap L_i|$, breaking ties arbitrarily.

\begin{proposition}\label{prop:residual}
The first $k=k_{s+1}$ lines miss at most $\sigma^2 n$ points. The first $K=k^{180}$ lines miss at most $k^{-10}n$ points.
\end{proposition}

Among the first $k$ lines, those containing fewer than $k^{-2}n$ points cover at most $n/k$ points in total. Thus the first bound ensures that almost all the points lie on lines containing at least $k^{-2}n$ points. The second bound makes the number of uncovered points small even compared with $k^{-2}n$. This will let us approximate the normalized global frame operator in Section~\ref{sec:triples} accurately enough to detect the contribution of each such line.

In Section~\ref{sec:structure} we bound the number of repeated joins from points outside the first $k_{i+1}$ lines to points on the first $k_i$ lines. In Section~\ref{sec:threshold} we use this bound to show that it suffices to cover all but $n/(2r)$ points with the first $k_s$ lines. Indeed, once we have covered substantially more than $D$ points, each remaining point must determine many repeated joins to the covered points.

The main work is to reach this threshold. In Section~\ref{sec:residual} we suppose that more than $n/(2r)$ points remain and work backwards through successively smaller collections of lines, keeping track of the remaining points near a vector subspace. At each step, either the number of points under consideration increases substantially, or the geometric results of Section~\ref{sec:concentration} allow us to pass to a proper subspace while retaining a substantial fraction of the points. The dimension can drop only a bounded number of times, so by the end of the iteration we would have more than $n$ points.

\subsection{Repeated joins between nested collections of lines}\label{sec:structure}

For disjoint subsets $A,B$ of $P$, define
\[
 R(A,B)=\sum_{x\in B}\bigl(|A|-|\{\ell(x,y):y\in A\}|\bigr)
\]
to be the number of repeated joins from points of $B$ to points of $A$. A line through $x\in B$ containing $j\ge1$ points of $A$ contributes $j-1$ repetitions at $x$. Since at most $D$ spanned lines pass through each $x$, we have
\begin{equation}\label{eq:lower}
                    R(A,B)\ge |B|(|A|-D).
\end{equation}

Let $A_j$ consist of the points of $P$ on the first $j$ lines, using all spanned lines if there are fewer than $j$. We call the first $K$ lines the \emph{covering lines}. For $0\le i\le s+2$ write $B_i=P\setminus A_{k_i}$ for the remaining points after the first $k_i$ lines.

For $j^2\le n$ we have
\begin{equation}\label{eq:layer}
                  \max_L |L\cap(P\setminus A_j)|\le 2n/j .
\end{equation}
Indeed, if there are at least $j$ spanned lines, then $jm_j\le n+\binom j2$ since two lines meet at most once. Every subsequent line contains at most $m_j$ points of $P$.

We use the gap between $k_i$ and $k_{i+1}$ to bound the number of repeated joins from the remaining points of $B_{i+1}$ to the points covered by the first $k_i$ lines.

\begin{lemma}\label{lem:reps}
We have
\begin{equation}\label{eq:reps}
 \max_L|B_0\cap L|\le2\sigma^2n,\qquad
 R(A_{k_i},B_{i+1})\le k_i^{-11}n^2\quad (0\le i\le s+1).
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows from~\eqref{eq:layer} with $j=k_0=C\sigma^{-2}$. For the second, fix $0\le i\le s+1$. Since $k_{i+1}^2\le K^2\le n$ by~\eqref{eq:near}, \eqref{eq:layer} gives
\[
             \max_L |B_{i+1}\cap L|\le \frac{2n}{k_{i+1}}=\frac{2n}{k_i^{180}}.
\]
A line through $x\in B_{i+1}$ containing $h\ge2$ points of $A_{k_i}$ contributes $h-1\le\binom h2$ repetitions at $x$. For each pair $y,z$ of these points choose lines $L_a,L_b$ among the first $k_i$ with $y\in L_a$ and $z\in L_b$. Since $x$ lies on neither line, $y\notin L_b$ and $z\notin L_a$. Summing the triple counts in Lemma~\ref{lem:trans} over all pairs of the first $k_i$ lines therefore gives
\[
 R(A_{k_i},B_{i+1})\ll k_i^2 n^2(2/k_i^{180})^{1/12}\ll k_i^{-13}n^2.
\]
This is at most $k_i^{-11}n^2$ since $k_i\ge C$ and $C$ is sufficiently large.
\end{proof}

\subsection{A sufficient covering condition}\label{sec:threshold}

To prove Proposition~\ref{prop:residual} it suffices to show that $|B_s|\le n/(2r)$. Indeed, whenever $|B_i|\le n/(2r)$ and $i\le s+1$, we have
\[
 |A_{k_i}|-D=n-|B_i|-D\ge n/(2r),
\]
since $D\le(1-1/r)n$ by~\eqref{eq:near}. Comparing~\eqref{eq:lower} and~\eqref{eq:reps} gives
\[
       |B_{i+1}|\le \frac{2r}{n}R(A_{k_i},B_{i+1})\le 2r k_i^{-11}n .
\]
Starting with $i=s$ gives $|B_{s+1}|\le\sigma^2n\le n/(2r)$. Taking $i=s+1$ then gives $|B_{s+2}|\le k^{-10}n$.

\subsection{Growth or a drop in dimension}\label{sec:residual}

\begin{proof}[Proof of Proposition~\ref{prop:residual}]
Suppose for a contradiction that $|B_s|>n/(2r)$. We work back through
$B_s\subseteq B_{s-1}\subseteq\cdots\subseteq B_0$, keeping track of the points near a vector subspace $W$. Passing from $B_i$ to $B_{i-1}$ restores the points covered by the first $k_i$ lines but missed by the first $k_{i-1}$. We also widen the neighborhood of $W$. If this brings in many points, our set grows. If it brings in few, we will find many lines on which the angle estimate of Lemma~\ref{lem:short} applies. The bisector argument will then let us pass to a proper subspace of $W$.

\subhead{A bound on the number of points in a cap}
Put $\rho=\sigma^{32}$. We claim that
\begin{equation}\label{eq:nocap}
        |B_0\cap Q|<\sigma n\qquad\text{for every cap $Q$ of radius $\rho$.}
\end{equation}
Indeed, $\sigma\le1/(1000\sqrt r)$ and $n^{\sigma^{15}}\ge k_0\ge\sigma^{-2}$ by~\eqref{eq:K} and~\eqref{eq:near}, since $180^{s+2}\ge\sigma^{-15}$. Also $\sum_L |S_L|^2\le2\delta_dn^2\le\sigma^2 n^2/200$ by~\eqref{eq:norm}. If a cap contained at least $\sigma n$ points of $B_0$, Lemma~\ref{lem:cap} would put at least $2\sigma n/3$ of them on one line, whereas~\eqref{eq:reps} allows at most $2\sigma^2 n$.

\subhead{The iteration}
Let $N_w(W)$ consist of the projective points at distance at most $w$ from $W$. At stage $i$ we consider
\[
 U=B_i\cap N_w(W),\qquad m=|U|,
\]
starting with $i=s$, $W=\R^r$ and $w=1/K$, so initially $U=B_s$. At each step we decrease $i$ by one and multiply $w$ by $F=10/\rho$. We will either keep $W$ and increase $m$ by a factor of at least $1.01$, or replace $W$ by a proper subspace and retain at least $10^{-5}m$ points of $U$.

There can be at most $r-1$ drops in dimension. Thus throughout the iteration
\[
 m\ge 10^{-5(r-1)}n/(2r)\ge 10^5\sigma n,\qquad w\le F^s/K<\rho/10.
\]
The width bound follows since $\log(10F^s/\rho)=O(r^2)$ and $\log K=180^{s+2}\log k_0$, taking $C$ sufficiently large. In particular, $W$ cannot be one-dimensional, since then $N_w(W)$ lies in a cap of radius $\rho$, contrary to~\eqref{eq:nocap}.

\subhead{One step}
For $i\ge1$ consider the larger set
\[
                   V=B_{i-1}\cap N_{Fw}(W)\supseteq U .
\]
If $|V\setminus U|\ge m/100$ we keep $W$ and take $V$ as our next set. Otherwise we will apply Lemma~\ref{lem:drop}. By~\eqref{eq:nocap}, each cap of radius $\rho$ contains fewer than $\sigma n\le10^{-5}m$ points of $U$. It remains to find $m^2/30$ pairs in $U$ satisfying~\eqref{eq:angles}.

By~\eqref{eq:reps}, no line contains more than $2\sigma^2n<2m/3$ points of $U$. Lemma~\ref{lem:low} therefore gives at least $m^2/18$ lines containing exactly two or three points of $U$. To apply Lemma~\ref{lem:short} we need $|S_L|\le w^3$ and at most one point of $P$ on $L$ outside $U$. If $L$ lies in $N_{Fw}(W)$, each extra point belongs either to $V\setminus U$ or to $A_{k_{i-1}}$. Since $|V\setminus U|<m/100$, few of our lines meet $V\setminus U$. Two points of $A_{k_{i-1}}$ on the same line would give a repeated join from a point of $U$, so~\eqref{eq:reps} controls the second possibility. We discard four types of lines.
\begin{itemize}
\item At most $m\sigma n$ lines leave $N_{Fw}(W)$. Indeed, two points of $U$ at distance at least $\rho$ span a vector plane in which every unit vector is a linear combination of their unit representatives with both coefficients of absolute value at most $1/\rho$. Thus their entire line lies within distance $2w/\rho\le Fw$ of $W$. There are at most $m\sigma n$ closer pairs by~\eqref{eq:nocap}.
\item At most $m^2/100$ lines meet $V\setminus U$, by counting pairs with one point in $U$ and one in $V\setminus U$.
\item At most $k_{i-1}^{-11}n^2\le\sigma^3n^2$ lines contain two or more points of $A_{k_{i-1}}$. Each such line contributes a repetition at each of its points in $U\subseteq B_i$, so this follows from~\eqref{eq:reps} with $i-1$ in place of $i$.
\item At most $2\delta_dn^2/w^6\le 2K^{-94}n^2\le\sigma^3n^2$ lines have $|S_L|>w^3$, by~\eqref{eq:norm} and $w\ge1/K$.
\end{itemize}
Since $\sigma n\le10^{-5}m$, at least $m^2/30$ lines remain. Every point of $P$ on a remaining line $L$ lies in $V$ or in $A_{k_{i-1}}$. The line avoids $V\setminus U$ and contains at most one point of $A_{k_{i-1}}$. Thus Lemma~\ref{lem:short} applies with $X=P\cap L$ and $Y=U\cap L$, giving a pair in $U$ satisfying~\eqref{eq:angles}. Different lines give different pairs.

Lemma~\ref{lem:drop} now gives a proper subspace $W'$ of $W$ with at least $10^{-5}m$ points of $U$ in $N_{Fw}(W')$. Taking $B_{i-1}\cap N_{Fw}(W')$ as our next set completes the step.

Since at most $r-1$ of the $s$ steps can lower the dimension, the final set has size at least
\[
             (1.01)^{s-r+1}10^{-5(r-1)}n/(2r)>n,
\]
a contradiction.
\end{proof}

\section{Repeated joins on the covering lines}\label{sec:triples}

Put $t=1-c_d=2/r$. Our goal in Sections~\ref{sec:triples} and~\ref{sec:space} is to show that $r$ is even and that the points of $P$ lie on $r/2$ pairwise skew lines spanning the space, each containing approximately $tn$ points. The main step is to show that every line containing a significant fraction of the points contains approximately $tn$ points.

To see why repeated joins matter, suppose that a covering line $L$ contains $\alpha n$ points. Each point of $P$ on $L$ has $(1-\alpha)n$ points to join outside $L$, but at most $(1-t+\delta_d)n$ distinct joins available. Thus if $\alpha$ is substantially smaller than $t$, we must account for at least $(t-\alpha-\delta_d)n$ repetitions at each point. We discard certain joins and remove a small exceptional set of points. At each retained point on $L$, the repetitions among the remaining joins then give a nearly complete matching between two sets of points on other covering lines.

In Section~\ref{sec:pair} we study collinear triples on three lines. In Section~\ref{sec:weights} we use the frame energy estimates to constrain the sizes and intersections of the covering lines. We combine these results in Section~\ref{sec:common-intersections} to obtain the matching, which we use in Section~\ref{sec:space} to complete the proof of Theorem~\ref{th:space}.

\subsection{Collinear triples on three lines}\label{sec:pair}

Recall that the covering lines are the first $K=k^{180}$ spanned lines in order of decreasing size. A \emph{transversal triple} consists of three collinear points of $P$, each lying on exactly one covering line, with the three covering lines distinct. If the three covering lines $L,L_1,L_2$ are coplanar, then $L_1$ and $L_2$ determine an unordered pair of intersection points $\{L\cap L_1,L\cap L_2\}$ on $L$. These points coincide if the three lines are concurrent.

\subhead{Collinear triples on a triangle}
In Section~\ref{sec:space} we will use the following lemma to bound the number of points on one side of a triangle.

\begin{lemma}\label{lem:extremes}
Let $X,Y,Z$ be finite nonempty sets of points on the three respective sides of a triangle in the real projective plane, excluding the vertices. Suppose that for each $x\in X$, all but at most $m$ points of $Y$ are collinear with $x$ and some point of $Z$, and similarly with the roles of $X$ and $Z$ reversed. Then $|Y|\le 2m+2$.
\end{lemma}
\begin{proof}
Choose representatives of the three corners of the triangle and orient the sides cyclically. On the side from $[e]$ to $[f]$, give $[ae+bf]$ the coordinate $\log|b/a|$. Each coordinate has at most two preimages. By Menelaus's theorem, three collinear points, one on each side, have ratios whose product is $-1$. Thus the logarithmic coordinates $u,v,w$ on the sides containing $X,Y,Z$, respectively, satisfy
\begin{equation}\label{eq:menelaus}
                             u+v+w=0 .
\end{equation}
Choose $x$ maximizing $u$ on $X$ and $z$ minimizing $w$ on $Z$. If $y\in Y$ is collinear with $x$ and some $z'\in Z$, then by~\eqref{eq:menelaus},
\[
 v(y)=-u(x)-w(z')\le -u(x)-w(z).
\]
If $y$ is collinear with $z$ and some $x'\in X$, the reverse inequality holds. All but at most $2m$ points of $Y$ satisfy both inequalities, and at most two points have the same coordinate.
\end{proof}

\subhead{Remark}
Lemma~\ref{lem:extremes} fails over $\C$, as the point set dual to the Fermat arrangement satisfies its hypotheses with $m=0$ and $|Y|$ arbitrarily large.

\subhead{Pairs of collinear triples}
How often can two transversal triples share a point on a covering line $L$ but determine different pairs of intersections on $L$? Consider, for example, two triangles with a common side $L$. On each triangle we choose three collinear points, one on each side away from the vertices, with the same point $x$ on $L$ for both triangles. Given $n$ choices on each line, there are at most $n^3$ ways to do this, since the choice of $x$ and one more point on each triangle determines the other two. We improve this bound when the two triangles have different pairs of vertices on $L$. We also allow three concurrent lines in place of either triangle, in which case the two intersections on $L$ coincide.

The next lemma also follows from a theorem of Makhul and Swanepoel~\cite[Theorem~7.1]{MS} on rich hyperplanes, applied to four lines in three-space. We give a direct proof using projectivities and cyclic order.

\begin{lemma}\label{lem:intersection-pairs}
Let $L,L_1,L_2,L_3,L_4$ be lines in a real projective space. Suppose that $L,L_1,L_2$ are distinct and coplanar, that $L,L_3,L_4$ are distinct and coplanar, and that
\[
          \{L\cap L_1,L\cap L_2\}\ne\{L\cap L_3,L\cap L_4\}.
\]
Choose at most $n$ points on each line, excluding all intersections of distinct lines among the five. There are $O(n^{8/3})$ ordered quintuples $(x,x_1,x_2,x_3,x_4)$ of chosen points with $x\in L$ and $x_i\in L_i$ for which both
\[
                    x,x_1,x_2\qquad\text{and}\qquad x,x_3,x_4
\]
are collinear. The implied constant is absolute. The two planes may differ. The triples of lines may share a second line, in which case the two entries on that line may coincide.
\end{lemma}
\begin{proof}
Write $A,B,C,E$ for the chosen sets on $L_1,L_2,L_3,L_4$, respectively. Fix $b\in B$ and $e\in E$. As $x$ varies on $L$, consider the pairs
\[
          \big(\ell(b,x)\cap L_1,\ \ell(e,x)\cap L_3\big).
\]
Both projections are projectivities, so these pairs form the graph of a projectivity from $L_1$ to $L_3$. Each point of $A\times C$ on this graph determines at most one quintuple with $x_2=b$ and $x_4=e$. We count the graphs with their labels $(b,e)$.

\subhead{Two grid points determine at most two labels}
Suppose distinct grid points $(a,c)$ and $(a',c')$ lie on a common graph, corresponding to $x,x'\in L$. Then $a\ne a'$ and $c\ne c'$. Let $P_a:L\to L_2$ be projection from $a$, and define $P_{a'}$ similarly. Since $P_a(x)=b=P_{a'}(x')$, we have
\[
                         x'=P_{a'}^{-1}P_a(x).
\]
The fixed points of $P_{a'}^{-1}P_a$ are precisely $L\cap L_1$ and $L\cap L_2$, possibly equal. Indeed, the projections agree at both points. If they agree at $z\ne L\cap L_2$, their common image differs from $z$, so $\ell(z,a)=\ell(z,a')=L_1$.

Likewise $c,c'$ give a projectivity taking $x$ to $x'$ whose fixed points are $L\cap L_3$ and $L\cap L_4$. By hypothesis the two projectivities have different fixed point sets. Distinct projectivities of a line agree on at most two points, and each possible $x$ determines both $b$ and $e$.

\subhead{Counting incidences}
Give $A$ and $C$ their cyclic orders on the real projective lines. For each label whose graph contains at least two grid points, traverse these points in cyclic order of their first coordinates, including the step back to the start. Measure a step by the sum of the shorter cyclic rank distances in the two coordinates. Since a projectivity preserves or reverses cyclic order, the total length for each label is at most $|A|+|C|\le2n$.

Over all $n^2$ or fewer labels there are at most $2n^{8/3}$ steps longer than $n^{1/3}$. For steps of length at most $n^{1/3}$, each of at most $n^2$ starting points has at most $4n^{2/3}$ possible successors, and each ordered pair occurs for at most two labels. Adding at most $n^2$ incidences from graphs containing just one grid point gives the desired bound.
\end{proof}

\subsection{Weights of lines and their intersections}\label{sec:weights}

All line indices range over the covering lines. Let $X_i$ consist of the points of $P$ on $L_i$ and on no other covering line. Put $P'=\bigcup_i X_i$ and $\eta=k^{-6}$. Give $L_i$ weight $\alpha_i=|X_i|/n$ and call it \emph{heavy} if $\alpha_i\ge k^{-2}$.

Each covering line contains at most $K-1$ intersections with other covering lines, so $\sum_i(m_i-|X_i|)\le K^2$. Among the first $k$ covering lines, those that are not heavy contribute at most $n/k$ points to $P'$. Thus Proposition~\ref{prop:residual} gives
\begin{equation}\label{eq:mass}
 \frac{|P'|}{n}\ge1-k^{-10}-K^2/n\ge1-\eta,\qquad
 \sum_{i:\,L_i\text{ heavy}}\alpha_i\ge1-\sigma^2-1/k-K^2/n\ge1-\sigma .
\end{equation}

To bound the total weight of the covering lines through a point or meeting a line, we approximate the normalized frame operator $2M/n$ by a weighted sum of projections. Let $V_i$ be the vector plane of $L_i$ and $\Pi_i$ the orthogonal projection onto $V_i$. We claim that
\begin{equation}\label{eq:planes}
 \left\|\sum_i\alpha_i\Pi_i-tI_r\right\|\le\eta .
\end{equation}
Indeed, $\|2M/n-tI_r\|\le2r^2\delta_d$ by~\eqref{eq:norm}. Summing the local frames $M_{L_i}$ misses at most $k^{-10}n$ points and counts at most $K^2$ incidences in excess. By the formula for the eigenvalues of $M_{L_i}$ in Section~\ref{sec:local-welch}, we have $\|2M_{L_i}-m_i\Pi_i\|=|S_{L_i}|$. Replacing $m_i$ by $|X_i|$ changes the sum $\sum_i m_i\Pi_i$ by at most $K^2$ in operator norm. Hence the left side of~\eqref{eq:planes} is at most
\[
 2r^2\delta_d+2k^{-10}+\frac{3K^2}{n}+\frac1n\sum_i|S_{L_i}|
 = O\bigl(r^2\delta_d+k^{-10}+K^2/n+\sqrt{K\delta_d}\bigr),
\]
by Cauchy--Schwarz and~\eqref{eq:norm}. This is $O(k^{-10})$ by~\eqref{eq:K} and~\eqref{eq:near}, which suffices.

For any vector subspace $W$ with orthogonal projection $\Pi_W$, we have $\tr(\Pi_W\Pi_i)\ge\dim(W\cap V_i)$, as we see by extending an orthonormal basis of $W\cap V_i$ to one of $W$. Taking the trace on $W$ in~\eqref{eq:planes} gives
\[
 \sum_i\alpha_i\dim(W\cap V_i)
 \le\tr\left(\Pi_W\sum_i\alpha_i\Pi_i\right)
 \le(t+\eta)\dim W .
\]
Let $\gamma(p)$ be the total weight of the covering lines through a projective point $p$. Taking $W$ to be the one-dimensional subspace representing $p$ and then the vector plane of a covering line $L_j$, we obtain
\begin{equation}\label{eq:gamma}
 \gamma(p)=\sum_{i:\,p\in L_i}\alpha_i\le t+\eta,\qquad
 2\alpha_j+\sum_{\substack{i\ne j\\ L_i\cap L_j\ne\varnothing}}\alpha_i\le 2(t+\eta).
\end{equation}
Call $p$ \emph{full} if $\gamma(p)\ge t-3\eta$. The point $p$ need not belong to $P$.

At a full point on $L_j$, the other covering lines through that point have total weight at least $t-\alpha_j-3\eta$. By~\eqref{eq:gamma}, all the other covering lines meeting $L_j$ together have weight at most $2(t-\alpha_j+\eta)$. Since each meets $L_j$ in just one point, this allows at most two full points on $L_j$ when $t-\alpha_j>12\eta$. We will use this observation in Section~\ref{sec:space}.

\subsection{A common pair of intersections}\label{sec:common-intersections}

For $x\in X_i$, the points of $P'\setminus X_i$ determine at most $D$ distinct joins to $x$. Each repetition gives a transversal triple through $x$. We will show that for almost every $x$ we can account for nearly all the repetitions forced by the degree bound using triples through $x$ that determine the same pair of intersections on $L_i$.

\begin{proposition}\label{prop:matching}
We can remove at most $\eta n/2$ points of $P'$ and choose a collection $\mathcal T$ of transversal triples of the retained points with the following properties. For each $i$, every retained point $x\in X_i$ belongs to at least
\begin{equation}\label{eq:triples}
                          (t-\alpha_i-3\eta)n
\end{equation}
triples of $\mathcal T$. If $x$ belongs to a triple of $\mathcal T$, then there are two distinct full points $p,q$ on $L_i$ such that
\begin{enumerate}
\item the covering lines of every triple of $\mathcal T$ through $x$ form a triangle with vertices $p,q$ on $L_i$, and
\item the pairs $\{y,z\}$ for which $\{x,y,z\}\in\mathcal T$ form a matching between the points of $P'$ on the other covering lines through $p$ and those on the other covering lines through $q$, leaving at most $4\eta n$ points unmatched on each side.
\end{enumerate}
\end{proposition}

\begin{proof}
At most $K^2n$ transversal triples have noncoplanar covering lines. Indeed, the three covering lines must include a skew pair. Otherwise, being noncoplanar and pairwise intersecting, they are concurrent, and every line meeting all three passes through their common point. This is impossible since each point of a transversal triple lies on exactly one covering line. For a fixed skew pair, each possible third point spans a plane with the first line. This plane meets the second line in at most one point, which together with the third point determines the line of the triple. Hence there is at most one transversal triple for each choice of a skew pair and a third point.

\subhead{Grouping the triples}
For each $x\in X_i$, group the transversal triples through $x$ with coplanar covering lines according to the pair of intersections they determine on $L_i$. If there are any such triples, choose a largest class and mark at $x$ every triple outside that class. Let $b_x$ be the number of triples marked at $x$. Since no class is larger than the chosen one, each marked triple has at least $b_x$ triples outside its own class. Thus at least $b_x^2$ ordered pairs of triples through $x$ determine different pairs of intersections on $L_i$. Summing Lemma~\ref{lem:intersection-pairs} over at most $K^5$ choices of the common covering line and two pairs of other covering lines, then applying Cauchy--Schwarz, gives
\[
       \sum_x b_x^2\ll K^5n^{8/3},\qquad
       \sum_x b_x\ll K^{5/2}n^{11/6}.
\]

\subhead{Counting repetitions}
We want every transversal triple on a line we keep to belong to the chosen class at each of its three points. We therefore discard the entire line if it contains a triple with noncoplanar covering lines or a triple marked at any of its points. Each discarded line meets each covering line at most once, so it contains at most $K^2$ ordered pairs of distinct points of $P'$. By~\eqref{eq:near}, the number of such pairs on discarded lines, divided by $n^2$, is at most
\[
 \frac{K^2}{n^2}\Bigl(K^2n+\sum_x b_x\Bigr)
 \ll K^4/n+K^{9/2}n^{-1/6}\ll K^{-12}.
\]
Thus we lose at most $\eta^2 n^2/4$ ordered pairs for $C$ sufficiently large.

Remove each $x\in X_i$ for which more than $\eta n/2$ points $y\in P'\setminus X_i$ have $\ell(x,y)$ discarded. This removes at most $\eta n/2$ points. Let $\mathcal T$ consist of all transversal triples of retained points lying on lines that were not discarded. If a retained point $x\in X_i$ belongs to any triples of $\mathcal T$, they all belong to the class chosen at $x$ and hence determine the same pair of intersections on $L_i$.

Fix a retained point $x\in X_i$. There are at least $|P'|-|X_i|-\eta n$ retained points $y\in P'\setminus X_i$ for which $\ell(x,y)$ was kept. These points determine at most $D$ distinct joins to $x$, so the number $R_x$ of repetitions among these joins satisfies
\[
 R_x\ge |P'|-|X_i|-\eta n-D\ge(t-\alpha_i-3\eta)n
\]
by~\eqref{eq:mass} and~\eqref{eq:near}. A line through $x$ containing $j\ge1$ such points contributes $j-1$ repetitions. These $j$ points lie on distinct covering lines, since otherwise one of those lines would contain $x$. Thus the line gives $\binom j2\ge j-1$ triples of $\mathcal T$ through $x$, proving~\eqref{eq:triples}.

\subhead{Excluding concurrency}
Suppose the covering lines of a triple of $\mathcal T$ through $x$ are concurrent at $p$. The covering lines of every triple of $\mathcal T$ through $x$ are therefore concurrent at $p$. Hence every line contributing to $R_x$ has all its other retained points on covering lines through $p$. Fix any covering line $L_j\ne L_i$ through $p$, whether or not it occurs in a triple through $x$. Of the $h$ other retained points on a line contributing to $R_x$, at most one lies on $L_j$. Thus we can count its $h-1$ repetitions using points outside $L_j$, giving
\[
       (t-\alpha_i-3\eta)n\le R_x\le(\gamma(p)-\alpha_i-\alpha_j)n .
\]
It follows that $p$ is full and, by~\eqref{eq:gamma}, that $\alpha_j\le4\eta$. Applying the same argument at a second point of the triple gives $\alpha_i\le4\eta$ as well. No covering line through $p$ is heavy, so $\gamma(p)\le\sigma$ by~\eqref{eq:mass}, a contradiction.

\subhead{The matching}
Now suppose $x$ belongs to a triple of $\mathcal T$. The two intersections $p,q$ on $L_i$ are distinct, so the covering lines of every such triple through $x$ form a triangle with vertices $p,q$ on $L_i$. No line through $x$ that was kept contains three retained points of $P'\setminus X_i$. Otherwise two of their covering lines would meet $L_i$ at the same point, giving a concurrent triple of covering lines. Thus each repetition gives exactly one triple, pairing a point on another covering line through $p$ with one on another covering line through $q$. Each such point determines a unique line through $x$, so these pairs form a matching.

There are $(\gamma(p)-\alpha_i)n$ points of $P'$ on the other covering lines through $p$, including any removed points. At least $(t-\alpha_i-3\eta)n$ are matched by~\eqref{eq:triples}. Thus $p$ is full, and by~\eqref{eq:gamma} at most $4\eta n$ are unmatched. The same holds for $q$.
\end{proof}

\newpage
\section{Forcing a triangle and completing the proof}\label{sec:space}

\begin{proof}[Proof of Theorem~\ref{th:space}]
Fix a collection $\mathcal T$ as in Proposition~\ref{prop:matching}. We call the points of $P'$ left after the removal in that proposition the \emph{retained points}.

\subhead{Bounding the weights of the heavy covering lines}
We claim that every heavy covering line has weight at least $t-12\eta$. Suppose some heavy covering line $L_Y$ has smaller weight. It contains a retained point since $k^{-2}n>\eta n/2$. By~\eqref{eq:triples} this point belongs to a triple of $\mathcal T$. By Proposition~\ref{prop:matching} its covering lines form a triangle with all three corners full. Write $X,Y,Z$ for the retained points on its sides $L_X,L_Y,L_Z$.

Each of $L_X,L_Z$ meets $L_Y$, so by~\eqref{eq:gamma} each has weight at most $t+\eta-k^{-2}<t-12\eta$. Thus by~\eqref{eq:triples} every retained point on any of the three sides belongs to a triple of $\mathcal T$. By Proposition~\ref{prop:matching}, the covering lines of each such triple form a triangle with two distinct full vertices on that side.

Suppose a side $L_j$ contains three distinct full points. Every other covering line passes through at most one of them. Thus by~\eqref{eq:gamma},
\[
 2(t+\eta)\ge 2\alpha_j+3(t-3\eta-\alpha_j).
\]
It follows that $\alpha_j\ge t-11\eta$, a contradiction. Hence the only full points on each side are its two corners. Thus the pair of vertices supplied by Proposition~\ref{prop:matching} is the same for every retained point on that side.

Fix $x\in X$. By Proposition~\ref{prop:matching}, all but at most $4\eta n$ points $y\in Y$ belong to a triple of $\mathcal T$ with $x$. Since $L_Y$ meets $L_X$ at one corner, the covering line of the third point must meet $L_X$ at the other, namely $L_X\cap L_Z$. Similarly, it must meet $L_Y$ at $L_Y\cap L_Z$. Thus it is $L_Z$, and the third point belongs to $Z$. Likewise, for each $z\in Z$ all but at most $4\eta n$ points of $Y$ complete a triple of $\mathcal T$ with $z$ and a point of $X$.

Applying Lemma~\ref{lem:extremes} with $m=4\eta n$ gives
\[
             (k^{-2}-\eta/2)n\le |Y|\le 8\eta n+2 ,
\]
a contradiction. This proves the claim.

\subhead{Counting the heavy covering lines}
Let $H$ be the number of heavy covering lines. By the claim and~\eqref{eq:gamma}, their weights lie between $t-12\eta$ and $t+\eta$. By~\eqref{eq:mass} and $t=2/r$,
\[
              \frac{r-1}{2}<\frac{1-\sigma}{t+\eta}\le H
              \le\frac{1}{t-12\eta}<\frac{r+1}{2} .
\]
Hence $2H=r$. In particular $d$ is odd. This proves Theorem~\ref{th:gap} and the gap in every even dimension.

By~\eqref{eq:planes} and~\eqref{eq:mass} the sum of the weighted projections on the heavy covering lines is bounded below by $(t-\eta-\sigma)I_r$. Their vector planes span $\R^r$ and hence form a direct sum, since $2H=r$.

Finally, suppose a point $p\in P$ lies off all the heavy covering lines. The lines spanned by $p$ with the points of $X_i$ on a heavy covering line $L_i$ are all distinct. Since the vector planes form a direct sum, $p$ lies in the span of at most one pair of heavy covering lines. For such a pair, the plane spanned by $p$ and one line meets the other in a unique point. Thus at most one line through $p$ meets two heavy covering lines, so the degree of $p$ is at least
\[
 (1-\sigma)n-1>(1-t+\delta_d)n,
\]
contrary to~\eqref{eq:near}. Thus every point lies on one of these $H$ lines.
\end{proof}

\clearpage
\section*{Acknowledgment of AI assistance}
ChatGPT was used extensively in developing the arguments and preparing this draft. The author has checked the proofs and takes responsibility for their correctness.

Some of the recent preprints cited in the introduction are AI-generated and have not been independently verified by the author. None of these results is used in the proofs of our theorems.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\item[]\hspace*{-\leftmargin}\emph{Numbering in citations refers to the linked versions.}
\bibitem{AIKN} J. Akiyama, H. Ito, M. Kobayashi and G. Nakamura, \emph{Arrangements of $n$ points whose incident-line-numbers are at most $n/2$}, Graphs Combin. 27 (2011), 321--326.
\bibitem{AKS} S. Artstein-Avidan, H. Kaplan and M. Sharir, \href{https://arxiv.org/pdf/2005.04918v1}{\emph{On radial isotropic position: Theory and algorithms}}, arXiv:2005.04918v1 (2020).
\bibitem{Barthe} F. Barthe, \href{https://doi.org/10.1007/s002220050267}{\emph{On a reverse form of the Brascamp--Lieb inequality}}, Invent. Math. 134 (1998), 335--361.
\bibitem{Beck} J. Beck, \emph{On the lattice property of the plane and some problems of Dirac, Motzkin and Erd\H os in combinatorial geometry}, Combinatorica 3 (1983), 281--297.
\bibitem{BMP} P. Brass, W. Moser and J. Pach, \emph{Research Problems in Discrete Geometry}, Springer, New York, 2005.
\bibitem{Copenhaver} M. S. Copenhaver, Y. H. Kim, C. Logan, K. Mayfield, S. K. Narayan, M. J. Petro and J. Sheperd, \href{https://doi.org/10.7153/oam-08-02}{\emph{Diagram vectors and tight frame scaling in finite dimensions}}, Oper. Matrices 8 (2014), no.~1, 73--88.
\bibitem{dB} M. de Borbon, \emph{Point-balanced arrangements in the real projective plane and the Hirzebruch property}, \href{https://arxiv.org/pdf/2610.09826v1}{arXiv:2610.09826v1}.
\bibitem{dBP} M. de Borbon and D. Panov, \emph{Complex hyperplane arrangements with the Hirzebruch property}, \href{https://hexagonmath.org/2612.05613v1}{Hexagon preprint 2612.05613v1} (2026).
\bibitem{dBPV} M. de Borbon, D. Panov and A. P. Veselov, \emph{Euclidean $\vee$-systems and real PK arrangements}, \href{https://arxiv.org/pdf/2607.04859v2}{arXiv:2607.04859v2}.
\bibitem{Dirac} G. A. Dirac, \emph{Collinearity properties of sets of points}, Quart. J. Math. Oxford Ser. (2) 2 (1951), 221--227.
\bibitem{Dum} A. Dumitrescu, \emph{The Dirac--Goodman--Pollack conjecture}, Discrete Comput. Geom. 72 (2024), 728--742. \href{https://arxiv.org/pdf/2204.06101}{arXiv:2204.06101}.
\bibitem{ES} G. Elekes and E. Szab\'o, \href{https://doi.org/10.1007/s00454-023-00556-3}{\emph{On triple lines and cubic curves: The orchard problem revisited}}, Discrete Comput. Geom. 72 (2024), 743--763.
\bibitem{Grunbaum} B. Gr\"unbaum, \href{https://faculty.washington.edu/moishe/branko/BG286%20On%20Dirac%27s%20conjecture.pdf}{\emph{Dirac's conjecture concerning high-incidence elements in aggregates}}, Geombinatorics 20 (2010), 48--55.
\bibitem{Han} Z. Han, \href{https://doi.org/10.37236/6688}{\emph{A note on the weak Dirac conjecture}}, Electron. J. Combin. 24 (2017), P1.63.
\bibitem{Hreal} T. B. Hughes, \emph{Real point sets with few lines through every point: All $n\ge8$ and twelve modulo-60 families}, \href{https://hexagonmath.org/2612.00175v1}{Hexagon preprint 2612.00175v1} (2026).
\bibitem{Hweak} T. B. Hughes, \href{https://doi.org/10.5281/zenodo.25792154}{\emph{A pseudoline with more than $0.321n+1$ vertices}}, preprint, version 2 (2026).
\bibitem{Hsurplus} T. B. Hughes, \href{https://doi.org/10.5281/zenodo.25780858}{\emph{Pseudoline incidences above $n^2/3$}}, preprint, version 2 (2026).
\bibitem{KLa} S. Konyagin and I. {\L}aba, \href{https://personal.math.ubc.ca/~ilaba/preprints/polyg_distances.pdf}{\emph{Distance sets of well-distributed planar sets for polygonal norms}}, \href{https://doi.org/10.1007/BF02771981}{Israel J. Math. 152 (2006), 157--179}.
\bibitem{KL} M. E. Kroeker and B. Lund, \emph{Ordinary lines, point degrees, and matroid density}, \href{https://arxiv.org/abs/2610.21415}{arXiv:2610.21415}.
\bibitem{Langer} A. Langer, \href{https://arxiv.org/abs/math/0012180}{\emph{Logarithmic orbifold Euler numbers of surfaces with applications}}, Proc. London Math. Soc. (3) 86 (2003), 358--396.

\bibitem{lattice} B. Lund, \emph{Point degrees in projective lattices and an affine deficit of nine}, \href{https://hexagonmath.org/2612.05835}{Hexagon 2612.05835} (2026).
\bibitem{LPS} B. Lund, G. B. Purdy and J. W. Smith, \href{https://doi.org/10.37236/4015}{\emph{A pseudoline counterexample to the strong Dirac conjecture}}, Electron. J. Combin. 21 (2014), P2.31.
\bibitem{MS} M. Makhul and K. J. Swanepoel, \emph{On sets with many determined $(d+1)$-rich hyperplanes}, \href{https://arxiv.org/pdf/2612.48916v1}{arXiv:2612.48916v1}.
\bibitem{Motzkin} Th. Motzkin, \href{https://doi.org/10.1090/S0002-9947-1951-0041447-9}{\emph{The lines and planes connecting the points of a finite set}}, Trans. Amer. Math. Soc. 70 (1951), 451--464.

\bibitem{Panov} D. Panov, \emph{Real line arrangements with Hirzebruch property}, \href{https://arxiv.org/pdf/1607.07709v2}{arXiv:1607.07709v2}.
\bibitem{PRNW} G. Petridis, O. Roche-Newton, M. Rudnev and A. Warren, \href{https://doi.org/10.1093/imrn/rnaa130}{\emph{An energy bound in the affine group}}, Int. Math. Res. Not. IMRN 2022 (2022), no.~2, 1154--1172.

\bibitem{RS} M. Rudnev and I. D. Shkredov, \href{https://doi.org/10.1112/mtk.12120}{\emph{On the growth rate in $\mathrm{SL}_2(\mathbf F_p)$, the affine group and sum-product type implications}}, Mathematika 68 (2022), 738--783.

\bibitem{ST} E. Szemer\'edi and W. T. Trotter, Jr., \emph{Extremal problems in discrete geometry}, Combinatorica 3 (1983), 381--392.
\bibitem{Thrubwell} N. Thrubwell, \emph{Collinear triples, cubic curves and visibility Ramsey}, \href{https://hexagonmath.org/2612.01655v1}{Hexagon preprint 2612.01655v1} (2026).
\bibitem{Welch} L. R. Welch, \href{https://doi.org/10.1109/TIT.1974.1055219}{\emph{Lower bounds on the maximum cross correlation of signals}}, IEEE Trans. Inform. Theory 20 (1974), 397--399.
\bibitem{dZ} F. de Zeeuw, \emph{Spanned lines and Langer's inequality}, \href{https://arxiv.org/abs/1802.08015}{arXiv:1802.08015}.
\end{thebibliography}
\endgroup
\end{document}